\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Geometric Bombieri-Lang Conjecture for Varieties of General Type},pdfauthor={Sayed Barez},
 pdfsubject={Heights and birational descent over function fields},
 pdfkeywords={Geometric Bombieri-Lang, function fields, rational points, general type, Witt jets}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[prop]{Example}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Dom}{Dom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\trdeg}{trdeg}

\allowdisplaybreaks[1]
\title{\LARGE The Geometric Bombieri--Lang Conjecture\\[3pt]for Varieties of General Type}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $K/k$ be a finitely generated extension of fields of characteristic zero with $k$ algebraically closed in $K$. We prove that a projective variety of general type over $K$ with Zariski-dense $K$-points is birational over $K$ to the base change of a projective variety over $k$. For every such constant model, its $k$-points account for all the $K$-points on a dense open subset of the original variety. This proves the general-type formulation of geometric Bombieri--Lang proposed by Xie. We first bound heights on a nonempty open by making a single ramified base change on a projective model. We then recover the target over the original constant field from the Hilbert points of the fibers of a dominant rational map. We include a proof of the uniform curve estimate used in the height argument, following the geometric Witt-vector method of OpenAI.
\end{abstract}

\section{Introduction}

Let $K/k$ be a finitely generated extension in characteristic zero. Throughout, $k$ is
algebraically closed in $K$, so $K/k$ is regular. A projective integral variety $X/K$ is
\emph{birationally constant} if there are a projective variety $T/k$ and a birational map
$\rho:T_K\dashrightarrow X$ over $K$. Following Xie \cite[Definitions~2.3--2.4]{Xie}, write
\[
       X(K)_\rho=\rho\big(T(k)\cap\Dom(\rho)(K)\big)
\]
for the points induced by this constant model. We use the inclusion $T(k)\subset T_K(K)$, and
we test general type on a smooth projective birational model.

\begin{theorem}[Geometric Bombieri--Lang]\label{thm:main}
Let $X/K$ be a projective integral variety of general type. If $X(K)$ is Zariski dense, there
is a geometrically integral projective variety $T/k$ and a birational $K$-map
$\rho:T_K\dashrightarrow X$. For every such constant model there is a dense open
$U_\rho\subset X$ such that
\[
                         U_\rho(K)\subseteq X(K)_\rho .
\]
\end{theorem}

This answers Conjecture~2.5 of \cite{Xie}, including the assertion about the remaining points.
In particular, if $X$ is not birationally constant, its $K$-points lie in a proper closed
subset, as in Xie and Yuan \cite[Conjecture~2.14]{XY}. The field of constants need not be
algebraically closed as a field, and the transcendence degree is arbitrary.

\subsection{Heights and the field of definition}

Suppose $r=\trdeg_k K>0$. Fix a smooth projective model $B/k$ of $K$, an ample line bundle $A$
on $B$ and an embedding $X\subset\PP^q_K$. A point $x\in X(K)$ gives a rational map
$s_x:B\dashrightarrow\PP^q_k$ defined away from a subset of codimension at least two. Let
$L_x$ be the unique extension to $B$ of $s_x^*\OO(1)$ on this open. Write
\begin{equation}\label{eq:height}
                         h_A(x)=L_x\cdot A^{r-1}.
\end{equation}

\begin{theorem}[Bounded height]\label{thm:height}
For every choice of the data in \eqref{eq:height} there are a nonempty open $U_0\subset X$
defined over $K$ and a constant $d$ such that $h_A(x)\le d$ for every $x\in U_0(K)$, provided
$X$ is of general type.
\end{theorem}

For $r=1$ this gives the height and generic-sequence formulations of
\cite[Conjectures~2.7--2.8]{Xie}. Over a function field, a bounded set of points can still be
Zariski dense. Section~\ref{sec:param} turns boundedness into a finite-dimensional parameter space over $k$. If
one of its components dominates $X$, the fibers of that map determine a projective model of
the target. Finiteness of dominant maps up to birational equivalence forces the model to
descend to $k$. A second finiteness argument, this time with fixed target, accounts for the
rational points themselves.

\subsection{The geometric input}

The height argument uses the following curve estimate, the empty-boundary curve case of the
uniform bound for log canonical divisors in \cite{Vojta}.

\begin{theorem}[Curve bound]\label{thm:curve}
Let $Y$ be a smooth projective integral variety of general type over an algebraically closed
field of characteristic zero, and let $H$ be very ample. There exist a dense open $U_Y\subset
Y$ and a constant $c>0$ such that every nonconstant morphism $f:C\to Y$ from a smooth
connected projective curve with $f(C)\cap U_Y\ne\varnothing$ satisfies
\begin{equation}\label{eq:curve}
                       \deg_C f^*H\le c\,(2g(C)-2).
\end{equation}
\end{theorem}

For fixed $Y,H$ the same open works for all curves. This quantifier is essential when the curves are obtained
by slicing the domains of different rational sections.
Sections~\ref{sec:ramification}--\ref{sec:descent} deduce the two main theorems from this
estimate. Section~\ref{sec:pieces} gives a consequence for lower-dimensional constant pieces.

For completeness, Sections~\ref{sec:jets}--\ref{sec:fixed} give a proof of
Theorem~\ref{thm:curve}. The Witt-vector construction and the reduction in relative dimension
follow the geometric argument of OpenAI \cite{Vojta}. The polynomial elimination step follows
\cite[Lemma~3.4]{abc}. We give the estimates for curves directly, using a common denominator
for all positive Witt coordinates. No arithmetic height inequality over number fields is used.

\subsection{Scope}

For varieties admitting a finite morphism to an abelian variety, the results of
Xie--Yuan and Gao give the special-locus statement, as recorded in
\cite[Theorem~2.9]{Xie}. Theorem~\ref{thm:main} has no condition on the Albanese map.

The special-locus formulation in \cite[Conjecture~2.6]{Xie} applies to arbitrary projective
varieties and uses the closure of the images of nonconstant rational maps from abelian
varieties. Our argument for lower-dimensional pieces removes the union of the
positive-dimensional subvarieties that fail to be of general type. Identifying these two
exceptional sets would require an additional argument.

\section{A ramified cover and bounded sections}\label{sec:ramification}

\begin{proof}[Proof of Theorem~\ref{thm:height} using Theorem~\ref{thm:curve}]
If $X(K)$ is not dense, remove its closure. We can therefore work with a dense set of
$K$-points. In particular $X$ is geometrically integral. Indeed it has a smooth $K$-point
since $K$ is perfect. The geometric components are permuted transitively and the point belongs
to exactly one, which must then be the only component. If $\dim X=0$ we get $X=\Spec K$ and
the result is immediate. Let $\dim X>0$.

Replacing $A$ by a positive multiple scales \eqref{eq:height} by a fixed constant, so we take
$A$ very ample. The model $B$ is geometrically integral by regularity of $K/k$. Properness of
projective space gives the map $s_x$ at every codimension-one point of $B$. Since $B$ is
smooth, line bundles extend uniquely across the complement of that domain.

\paragraph{Making the total space of general type.}
Resolve the closure of \(X\) in \(B\times\mathbf P^q\) by a smooth projective \(Z\), writing
\(g:Z\to B\), \(j:Z\to\mathbf P^q\). Its generic fiber is smooth and birational to \(X\),
whence \(Z\) is geometrically integral. In additive notation, for $N$ sufficiently large,
\[
                         K_Z+Ng^*A\quad\text{is big}.
\]
In fact for very ample \(H_0\) on \(Z\), some positive \(m\) makes \(mK_Z-H_0\) effective on
the generic fiber. The canonical bundles agree there up to a constant line. The nonzero
coherent direct image of this twist has a nonzero section after tensoring by \(mNA\) for large
\(N\). Thus $m(K_Z+Ng^*A)$ is the sum of $H_0$ and an effective divisor.

Choose \(D\in|2NA|\) with \(D\) and \(g^*D\) smooth by applying Bertini on both varieties to
the same basepoint-free linear system in characteristic zero. The parameter open has a
\(k\)-point since \(k\) is infinite. The double cover \(\pi:B'\to B\) specified by this
section and \(NA\), and its pullback \(p:Z'\to Z\), are smooth and geometrically integral.
Each branch divisor is nonempty and geometrically reduced, so its valuation at a geometric
component precludes a square. Write \(g':Z'\to B'\). The double cover formula gives
\(K_{Z'}=p^*(K_Z+Ng^*A)\), which is big by finiteness of $p$. Choose a very ample \(H\) on
\(Z'\) such that \(H-p^*j^*\mathcal O(1)\) is nef.

For the double cover formula, the ramification divisor of $p$ is the zero divisor of the
tautological square root of the branch section, and its class is $p^*g^*(NA)$. This choice of
cover depends on the model and the polarization alone. The passage to $B'$ will only be used
to estimate degrees.

\paragraph{A common open.}
Apply Theorem~\ref{thm:curve} to \(Z'_{\bar k}\). The image under the finite \(p\) of the
excluded proper closed subset is proper in \(Z_{\bar k}\). Taking the finite union of its
conjugates (the subset is defined over a finite extension) gives a proper closed subset
defined over \(k\). Remove its generic fiber and restrict to an open on which the generic
resolution is an isomorphism to obtain a nonempty open \(U_0\subset X\). For every \(x\in
U_0(K)\) the rational section of \(g\) lifts by base change to a rational section
\(\sigma':B'\dashrightarrow Z'\) whose generic image belongs to the good open geometrically.

\paragraph{Slicing a section.}
For \(r>1\) take a general smooth complete intersection curve \(C\) of \(r-1\) members of
\(|A|\) over \(\bar k\). It avoids the indeterminacy of \(s_x\) and the finite projection of
the indeterminacy of \(\sigma'\), since these have codimension at least two. Arrange
transverse meeting with the branch divisor and that \(C'=\pi^{-1}(C)\) meets the good locus
for \(\sigma'\). Indeed the bad locus in \(B'\) is proper and its image in \(B\) is proper.
When \(r=1\) take the entire base for \(C\). The double cover \(C'\) is smooth connected with
\(2g(C')-2=2(2g(C)-2)+2N A^r\) fixed by adjunction. The section on \(C'\) is nonconstant since
it projects to the inclusion. On $C'$ the composite $j p\sigma'$ equals $s_x\pi$. The nef
difference in our choice of $H$ and the degree two of $C'\to C$ therefore give
\begin{equation}\label{eq:slice}
                2h_A(x)\le\deg_{C'}(\sigma')^*H\le c(2g(C')-2).
\end{equation}
The curve can depend on $x$. The right side of \eqref{eq:slice} depends only on the fixed data
since $2g(C)-2=(K_B+(r-1)A)\cdot A^{r-1}$. This proves the bound over the original field $K$.
\end{proof}

\begin{cor}\label{cor:generic}
Let $K$ be the function field of a smooth projective curve over $k$, and let $X$ be of general
type. Every generic sequence in $X(K)$ has bounded height with respect to any fixed ample height.
\end{cor}
\begin{proof}
A sequence is generic if every infinite subsequence is Zariski dense. Only finitely many of
its terms can lie outside $U_0$. For a projective embedding, the height is the degree of the
hyperplane bundle pulled back along a section, with the usual bounded ambiguity for a change
of model. Every ample bundle has a very ample positive power, and its height scales by that
power up to a bounded function. Apply Theorem~\ref{thm:height} to the corresponding embedding.
\end{proof}

\section{A bounded parameter space over the constants}\label{sec:param}

\begin{prop}\label{prop:param}
Suppose $r>0$, fix the data of Theorem~\ref{thm:height} with $A$ very ample, and let
$\Sigma\subset X(K)$ have bounded height. There are finitely many geometrically integral
projective $k$-varieties $V_i$ and rational maps $f_i:(V_i)_K\dashrightarrow X$ such that
\[
          \Sigma\subseteq\bigcup_i f_i\big(V_i(k)\cap\Dom(f_i)(K)\big).
\]
If $\Sigma$ is dense in $X$, at least one $f_i$ is dominant.
\end{prop}
\begin{proof}
Take a nonnegative integer $d$ bounding $h_A$ on $\Sigma$. The point $x$ is represented by a
tuple of global sections of $L_x$, since the pulled-back coordinates extend across codimension
two by normality of $B$. Choose a nonzero coordinate and let $D_x$ be its zero divisor. It is
effective with $D_x\cdot A^{r-1}=h_A(x)$.

A finite linear projection $\ell:B\to\PP^r_k$ over the infinite field $k$ has
$\ell^*\OO(1)=A$. The effective divisor $\ell_*D_x$ on $\PP^r_k$ has degree $h_A(x)$ by the
projection formula, and
\[
                             \ell^*\ell_*D_x\ge D_x .
\]
In fact a prime component of $D_x$ contributes its coefficient times a positive residue degree
to its image divisor, and pullback multiplies by a positive ramification index. Subtracting
$D_x$ gives a nonzero section of $h_A(x)A-L_x$. Multiplying by a suitable power of a
hyperplane section gives a nonzero section of $dA-L_x$. Multiply every coordinate by this same
section. The resulting tuple represents the original point and belongs to the single vector space
\[
                            H^0(B,\OO_B(dA))^{\oplus(q+1)}
\]
over $k$.

Let $P$ be the reduced closure, in the projective space of these tuples, of one chosen
representative for every $x\in\Sigma$. Evaluation at the generic point of $B$, using any
trivialization there, is a rational map from this projective space over $K$ to $\PP^q_K$.
Every $k$-rational tuple lies in its domain, since some coordinate is a nonzero section. The
chosen tuples are still dense in $P_K$. Indeed on an affine chart any equation with
coefficients in $K$ can be expanded in a $k$-basis of the finite-dimensional span of those
coefficients. Vanishing on $k$-points forces each resulting equation over $k$ to vanish.

It follows that evaluation lands in $X$ wherever defined on $P_K$. Each irreducible component
$V_i$ of $P$ has a dense set of $k$-points, as is seen by removing the other components. The
smooth-point argument of Section~\ref{sec:ramification} gives geometric integrality. Taking
the restrictions of evaluation gives the required maps, and a finite union of proper closed
subsets cannot contain a dense set in the integral variety $X$.
\end{proof}

\section{Descent by the Hilbert points of the fibers}\label{sec:descent}

\subsection{A finite-orbit criterion}

Put $\Omega=\overline K$ and $\Gamma=\Aut(\Omega/k)$. We will use the finiteness of dominant
rational maps in two ways. For a fixed integral source over an algebraically closed field of
characteristic zero, dominant rational maps to projective targets of general type have only
finitely many equivalence classes, where equivalence is by birational change of target. This
is the Maehara--Severi finiteness theorem, in the form of \cite[Corollary~1.4]{HM}. See also
\cite[Introduction]{BJR}. For a fixed target of general type the set of dominant rational maps
itself is finite by Kobayashi--Ochiai, or by the first assertion and finiteness of the
birational automorphism group of the target. See \cite[Theorem~5.4]{BJ} with empty boundary.

Smooth projective models suffice for both assertions. To pass from the complex statements to
any algebraically closed field of characteristic zero, a countably infinite list of
counterexamples would descend to a countably generated field over $\Q$, which embeds in $\C$.
Distinctness of two maps to a fixed target persists. For varying targets, two maps are
equivalent precisely when the closure of their joint image projects birationally to each
target. The dimensions and generic degrees in this test are invariant under algebraically
closed field extension. General type is preserved as well, by base change for pluricanonical
sections on smooth models.

\begin{lem}\label{lem:orbit}
Let $P$ be projective over $k$ and let $Z\subset P_K$ be a closed subscheme. If the orbit of
$Z_\Omega$ under $\Gamma$ is finite, then $Z$ is defined over $k$.
\end{lem}
\begin{proof}
An element $a\in K$ with finite $\Gamma$-orbit belongs to $k$. Otherwise $a$ would be
transcendental over $k$ by relative algebraic closedness. Include it in a transcendence basis
of $\Omega/k$. Translation of this basis element by each integer, keeping all the others
fixed, extends to an automorphism of $\Omega/k$, giving infinitely many images.

Embed $P$ in projective space over $k$. In each degree the subspace of the homogeneous ideal
of $Z$ is a $K$-rational point of a Grassmannian with finite orbit. Its affine Pl\"ucker
ratios lie in $k$ by the preceding argument. The subspaces therefore descend to $k$. Their
ideal relations descend by faithful flatness, giving the result.
\end{proof}

\subsection{Recovering a model of the target}

\begin{prop}\label{prop:recover}
Let $V/k$ be geometrically integral and projective. If there is a dominant rational $K$-map
$f:V_K\dashrightarrow X$ to a projective variety of general type, then $X$ is birationally
constant.
\end{prop}
\begin{proof}
Let $G_f\subset V_K\times X$ be the closure of the graph. Generic flatness for $G_f\to X$
gives on a dense open a family of closed subschemes of $V_K$ with fixed Hilbert polynomial
$P_f$. The classifying map is
\begin{equation}\label{eq:hilbert}
           \tau_f:X\dashrightarrow\Hilb^{P_f}(V)_K,
                     \qquad x\longmapsto [(G_f)_x].
\end{equation}
Write $T'$ for its reduced image closure. A dominant image of a geometrically integral variety
is geometrically integral, so both $X$ and $T'$ are geometrically integral.

We claim that $\tau_f$ is birational onto $T'$. Shrink the flatness open inside the image of
$\Dom(f)$, which contains a dense open by constructibility. Each geometric fiber now meets
$\Dom(f)$, and on that domain its points determine the value of $f$. Distinct geometric points
of the chosen open therefore give distinct subschemes. The resulting generically injective
dominant map is birational in characteristic zero.

Birational change of the target leaves $T'$ unchanged. Indeed, on opens identified by the
change of target the two graph closures agree, as they are closures there of the same dense
graph. Their general fibers give the same Hilbert points. The construction also commutes with
extension of fields, by flat base change of graph closures and of the flat families in
\eqref{eq:hilbert}.

All $\Gamma$-conjugates of $f_\Omega$ have the same source $V_\Omega$ and targets of general
type. Finiteness up to birational change of target shows that $T'_\Omega$ has finite orbit.
Apply Lemma~\ref{lem:orbit} to the projective Hilbert scheme. We obtain $T'=T_K$ with $T/k$
geometrically integral and projective. The inverse of $\tau_f$ gives the required birational
map $\rho:T_K\dashrightarrow X$ over $K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $K=k$ the assertion follows by taking $T=X$, and for any other constant model by
restricting to an isomorphism open. When $\dim X=0$ the dense point hypothesis gives $X=\Spec
K$. Take $r>0$ and $\dim X>0$. The set $\Sigma=U_0(K)$ from Theorem~\ref{thm:height} is dense
and bounded. Proposition~\ref{prop:param} gives a dominant map from a constant variety, and
Proposition~\ref{prop:recover} supplies the first assertion.

Now fix \emph{any} model $\rho:T_K\dashrightarrow X$ as in the theorem. On a dense open
$U\subset U_0$ the map $\rho^{-1}$ is an isomorphism onto an open of $T_K$. Remove from $U$
the closures of all nondominant images in Proposition~\ref{prop:param}. For every remaining
dominant $f_i$, the composite
\[
                   g_i=\rho^{-1} f_i:(V_i)_K\dashrightarrow T_K
\]
is a dominant rational map with fixed source and fixed general-type target after extension to
$\Omega$. Its graph has finite $\Gamma$-orbit by fixed-target finiteness.
Lemma~\ref{lem:orbit} applied to $V_i\times T$ shows that this graph descends to $k$.

Let $x\in U(K)$ and write $x=f_i(v)$ with $v\in V_i(k)$ in the evaluation domain. The
composite is defined at $v$ because $x$ is in the isomorphism open. The fiber of the descended
graph above $v$ consists after base change of the single reduced point $\rho^{-1}(x)$. A
finite type $k$-scheme that becomes a single reduced rational point over $K$ is $\Spec k$ by
faithful flat descent of isomorphisms. Thus $\rho^{-1}(x)\in T(k)$. Taking $U_\rho=U$ proves
the second assertion.
\end{proof}

\section{Lower-dimensional constant pieces}\label{sec:pieces}

\begin{cor}\label{cor:pieces}
Let $X/K$ be any projective variety. Suppose $\Sigma\subset X(K)$ has the property that every
positive-dimensional integral closed subvariety containing a point of $\Sigma$ is of general
type. Then finitely many birationally constant closed subvarieties, including the irreducible
components of $\overline\Sigma$, have constant models inducing all the points of $\Sigma$.
\end{cor}
\begin{proof}
Each component $W$ of the closure contains a dense subset of $\Sigma$, as is seen away from
the other components. If $\dim W>0$, apply Theorem~\ref{thm:main} to $W$ and retain the open
covered by its model. A zero-dimensional component with a $K$-point is $\Spec K$ and is
already constant. The points missed by all the chosen models have closure of strictly smaller
dimension. Apply the same argument to this remaining set and proceed by induction.
\end{proof}

In particular Corollary~\ref{cor:pieces} applies to the $K$-points outside the union of all
positive-dimensional geometric subvarieties failing general type. Any integral $K$-subvariety
through such a point has a geometric component through the point, and general type of the
geometric components can be tested after base change and resolution.

\begin{example}[A constant surface]
Let $k$ be algebraically closed, let $C_0/k$ be a smooth projective curve of genus at least
two and put $K=k(C_0)$. On $X=(C_0\times C_0)_K$ the points $(\eta,c)$ with $\eta$ the generic
point of $C_0$ viewed as a $K$-point and $c\in C_0(k)$ are missed by the displayed constant
model of $X$. They are induced by the constant curve $\{\eta\}\times (C_0)_K$. This
illustrates why the open in Theorem~\ref{thm:main} is needed, as in \cite[Example~2.12]{XY}.
\end{example}

\section{The curve estimate and filtered Witt coordinates}\label{sec:jets}

We now prove the geometric input used in Section~\ref{sec:ramification}. We follow the
construction and geometric bound of \cite{Vojta}, specializing to smooth projective curves as
sources. Fix an algebraically closed field of characteristic zero. All families in the next
statement are of finite type.

\begin{prop}[Bounded-degree alternative]\label{prop:cuts}
Let $\mathcal Y\to S$ be a smooth projective family in $\PP^N_S$ over an integral base, with
geometrically integral fibers and geometric generic fiber of general type. Write $H$ for the
relative hyperplane class. After replacing $S$ by a nonempty open, there exist $D\ge1$ and
$c>0$ with the following property on every geometric fiber $Y$. For each nonconstant morphism
$f:C\to Y$ from a smooth projective integral curve, either
\[
                        \deg_C f^*H\le c(2g(C)-2)
\]
or $f(C)$ is contained in the zero set of a form of degree at most $D$ that does not vanish
identically on $Y$.
\end{prop}

A fiber of dimension zero gives this assertion vacuously. Write $n>0$ for the relative
dimension. Sections~\ref{sec:jets}--\ref{sec:deriv} prove the proposition.
Section~\ref{sec:fixed} passes from cuts whose equations may vary with the curve to a single
open subset of $Y$.

\subsection{Two gradings on Witt coordinates}

Fix \(m\ge1\), put \(P=p^m\) and take \(W=W_{m+1}\) over an algebraically closed field \(F\)
of characteristic \(p\). Use the usual slot coordinates \(x_0,\ldots,x_m\). Their weights are
\(p^j\), their energies \(jp^j\) for \(0\le j\le m\). For a monomial we sum the weights or
energies of its factors with multiplicity. Thus only the weight counts the zeroth slot. A Witt
sum has slot \(j\) homogeneous of joint weight \(p^j\), as follows from the ghost equations
over the integers. In a product of pure slots \(V^i[a]V^j[b]\) the result in characteristic
\(p\) is \(V^{i+j}[a^{p^j}b^{p^i}]\), zero beyond length. Here \([a]=(a,0,\ldots)\) and \(V\)
shifts right. These are the usual $p$-typical Witt identities. For the product formula one can
compare the ghost polynomials in level $h$ modulo $p^{h+1}$ over the universal integer
polynomial ring, then reduce the resulting slots modulo $p$. Every vector is the Witt sum of
its pure slots. Each product has energy at most \((i+j)p^{i+j}\) in that slot, and sums retain
the bound, since no slot higher than the output level occurs. Consequently slot \(j\) of a
Witt polynomial has energy at most \(jp^j\), with constants taken to have energy zero.

For $i>0$ let $I_i\subset W(R)$ denote the ideal of vectors whose slots below $i$ vanish, for
an $F$-algebra $R$. The product formula gives $I_iI_j\subset I_{i+j}$ and $I_1^{m+1}=0$.
Multiplication by $[u]$ scales the $j$th slot by $u^{p^j}$. We use both identities in the pole
calculation below.

\subsection{The bundle of polynomials on jets}

For a smooth lift of a smooth \(n\)-fold \(Y_p\) over \(W(F)\), use the space of Witt jets,
whose points over any \(F\)-algebra \(R\) are the points on the lift over \(W(R)\). On a
lifted \'etale chart this space is the base chart times affine \(nm\)-space, by unique lifting
across the nilpotent ideal of positive levels. In these coordinates let \(J_t\) consist of
polynomials in the positive slots of energy at most \(t\), with regular base coefficients.
These polynomials form a finite-rank vector bundle on \(Y_p\). Indeed for a regular coordinate
function \(y\) its slot \(j>0\) is
\[
             \sum_i(\partial y/\partial x_i)^{p^j} x_{ij}
                        +Q_j(x_{i\ell},\,\ell<j).
\]
The matrix is computed on the special fiber. For \'etale coordinates introduce auxiliary
equations with invertible auxiliary Jacobian and solve one slot at a time. In length \(j+1\)
the top slot is a square-zero ideal, acted on through the \(p^j\)-th power of the base. This
gives the formula, since inverting the entrywise Frobenius power of the auxiliary Jacobian
uses only base functions. The polynomial bound gives the energy estimate inductively. This
also treats morphisms of smooth lifts. Order multidegrees lexicographically from level \(m\)
down to 1. Replacing a top-level linear term by a lower term lowers this order. The resulting
filtration has factors
\begin{equation}\label{eq:symbols}
               \bigotimes_{j=1}^m\operatorname{Sym}^{u_j}
                   ((F_{\rm abs}^{j})^*\Omega^1_{Y_p/F}),
             \qquad \sum_j jp^j u_j\le t,
\end{equation}
with \(F_{\rm abs}\) absolute Frobenius. Pullback sends polynomials of energy at most \(t\)
into the corresponding bundle on the source.

The coordinate space of jets can have nonlinear transition maps. It is the sheaf of
polynomials of bounded energy that we filter as a vector bundle. The factor in
\eqref{eq:symbols} with all $u_j=0$ consists of functions on the special fiber.

\section{A section with negative twist}\label{sec:negative}

\subsection{Spreading a flag}

Let $Y$ now denote the geometric generic fiber of $\mathcal Y/S$ in characteristic zero. On a
smooth projective modification \(\rho:Y^*\to Y\), choose a complete flag in
\(\rho^*\Omega_Y^1\) with line quotients \(L_1,\ldots,L_n\), resolving the graph of a rational
flag. In additive notation choose
\[
                 d\sum_i L_i=d\rho^* K_Y\sim A+\rho^*H+E
\]
with \(A\) very ample, \(E\) effective and \(d>0\), using bigness. All these data spread,
after a generically finite change of the family parameter if needed. A finite list of data on
the geometric generic fiber is defined over a finite extension of its function field. After
shrinking, the changed parameter covers a dense open, which suffices for a statement on all
its geometric fibers. Descend all data to a finite type model over \(\mathbb Z\), localizing
to preserve projectivity, smoothness, geometric integrality, the flag and relation, and the
birational isomorphism on dense opens. Additional finite data below are treated in the same
way. The original family after base change and shrinking thus factors through this good locus.

In particular, all numerical constants obtained by this finite spreading can be used on a
common open of $S$. If we used a generically finite change, we restrict to an open over which
it is surjective. We can then test a geometric fiber after choosing any point over its
parameter. We will specialize the curve map and this chosen parameter together in
Section~\ref{sec:deriv}.

\begin{lem}\label{lem:negative}
Set \(H_m=\sum_{j=1}^m1/j\), \(M=d(nm+1)/H_m\), \(\lambda=TP\), \(t=M\lambda\), where the
positive integer \(T\) clears the denominator of \(M\). One can fix \(m,T\) independent of
\(p\) so all such reductions with lifts have
\begin{equation}\label{eq:twist}
                   0\ne \sigma\in H^0(Y_p,J_t(-\lambda H)).
\end{equation}
\end{lem}
\begin{proof}
On the reduced \(Y^*\) refine \eqref{eq:symbols} by the flag and twist the pulled back bundle
by \(-\lambda(\rho^*H+E)\). Triangular changes of adapted frames give line quotients indexed
by the monomials \(a=(a_{ij})\) of energy \(\sum_{ij} jp^j a_{ij}\le t\). They are
\[
          \lambda A+\sum_i z_i L_i,\qquad
          z_i=\sum_j p^j a_{ij}-d\lambda .
\]
Put \(u=\sum_i|z_i|/\lambda\). The value of \((h^0-h^1)/\lambda^n\) for each quotient is
\begin{equation}\label{eq:est}
                       A^n/n!+O(\lambda^{-1}+u+u^n).
\end{equation}
The constant depends only on fixed spread data. At zero deviation this is the Hilbert
polynomial and relative Serre vanishing after shrinking. Express each \(L_i\) as a difference
of very ample bundles. Changing a coefficient by one affects \(h^0,h^1\) by at most the sum of
the adjacent cohomology dimensions on a hyperplane section, by the exact restriction sequence.
In dimension \(a\), twists of total absolute coefficient \(b\) in these fixed ample classes
and \(A\) have cohomology \(O((1+b)^a)\) by induction from dimension zero, telescoping from
the structure sheaf. At each depth choose a proper cut for each of finitely many bundles, then
spread these finite choices through depth \(n\) using semicontinuity. Thus the change is
\(O(\lambda u(1+\lambda+\lambda u)^{n-1})\), giving \eqref{eq:est}.

\paragraph{Averaging over monomials.}
With uniform counting measure on the arrays, for fixed \(m\) the coordinates \(jp^ja_{ij}/t\)
converge in moments as \(T\to\infty\) to uniform simplex coordinates, uniformly in \(p\).
Indeed the mesh of the rectangular grid is at most \(m/(MT)\) in every direction, so
normalized Riemann sums converge uniformly. Add one slack coordinate for a total \(N_0=nm+1\).
Represent the simplex vector by \(U_\ell=E_\ell/S\) with independent mean-one exponentials
\(E_\ell\) and \(S=\sum E_\ell\) independent of \(U\) by change of variables. For row \(i\),
put \(b_\ell=1/j\) on that row, zero elsewhere, then subtract \(H_m/N_0\) from every entry.
Thus \(\sum b_\ell=0,\ |b_\ell|\le1,\ \sum b_\ell^2\le\sum_{j\ge1}j^{-2}\). At \(v=\pm1/2\),
\[
  \log\mathbb E\exp(v\sum b_\ell E_\ell)
    =\sum_\ell(-v b_\ell-\log(1-vb_\ell))\le 2v^2\sum_\ell b_\ell^2 .
\]
Hence the \(L^a\) norm of \(\sum b_\ell U_\ell\) is at most \(C_a/N_0\) for each fixed
\(a\ge1\), by independence and \(\|S\|_a\ge N_0\). The limit of \(z_i/\lambda\) in
distribution is \(M\sum b_\ell U_\ell\), so the limiting \(L^a\) norm of \(u\) is at most \(n
C_a d/H_m\). Take \(a=1,n\), first choose \(m\) large, then \(T\) large. The mean of the
expression in \eqref{eq:est} is then strictly positive, since $A^n>0$ is fixed. For a short
exact sequence of bundles the long exact cohomology sequence gives the middle value of
$h^0-h^1$ at least the sum for the two end terms, the excess being the rank of the connecting
map from the last $H^1$ to the first $H^2$. Thus the long exact sequence makes \(h^0-h^1\)
superadditive along filtrations, hence the twisted bundle has a nonzero section. Multiply by
the section of \(\lambda E\) and descend by \(\rho_*\mathcal O=\mathcal O\) and projection
formula to obtain \eqref{eq:twist}.
\end{proof}

\section{Projection of the high-index locus}\label{sec:index}

For a polynomial \(Q\) on \(W^b\), let \(i_z Q\) be the least weight in \(Q(z+\Delta)\) using
Witt addition, and \(+\infty\) for zero. Indices add under products. For each multi-index
$\alpha$ take the coefficient of $\Delta^\alpha$ in $Q(U+\Delta)$ as a new polynomial in $U$.
Taking this coefficient lowers the index by at most its weight and lowers
the weighted degree bound by that weight. The first assertion follows by expanding with two
increments and associativity, the second by homogeneity.

\begin{lem}[Base projection, after {\cite[Lemma~3.4]{abc}}]\label{lem:index}
Fix positive integers $m,b$ and positive reals $A_0,\delta$. For all sufficiently large
$p$ and every nonzero polynomial $Q$ on $W_{m+1}^b$ of weight at most $A_0P$, the
projections to the zeroth slots of the points $z$ with $i_z Q\ge\delta P$ lie in
the zero set of a nonzero polynomial in $b$ variables. Its degree is bounded in terms
of $m,b,A_0,\delta$ alone.
\end{lem}
\begin{proof}
We induct on \(m\). When $m=0$ one has $P=1$, and $Q$ itself suffices. Remove one final slot \(y\) at a time.
Its degree \(a\) is at most the current weight bound divided by \(P\), and we will take
\(p>a\). Let \(D\) extract the linear increment in the penultimate slot of the same vector. It
is an invariant derivation of weight \(P/p\), with \(D^p=\partial_y\). Indeed on the last two
slots subgroup its expression in coordinates \(x,y\) is \(\partial_x-x^{p-1}\partial_y\) by
the Witt sum. The \(p\)-th iterate is a derivation, takes \(y\) to \(-(p-1)!=1\), and kills
the other coordinates. Invariance propagates the identity at the origin to the group. The derivation $D$ preserves the field of rational functions in the
remaining variables and sends \(y\) into that field by triangularity.

Over that field \(Q,DQ,\ldots,D^aQ\) form a basis in degree \(\le a\) in \(y\). A first
dependence would make a smaller span stable by \(D\), so it would contain all
\(\partial_y^jQ\), \(0\le j\le a\), which have distinct degrees. Take the determinant of their
coefficient matrix in powers of \(y\), using the \(D\)-iterate basis. It is nonzero and
independent of \(y\). Adding each positive column times its power of \(y\) into the constant
column exhibits the determinant in the ideal of the iterates. Therefore index falls by at most
\(aP/p\), while degree grows by at most a factor \(a+1\). For a polynomial independent of $y$,
translation of the remaining coordinates is exactly translation on the product in which this
particular Witt vector is shortened by one slot. The index is therefore unchanged by this
projection. In the fixed number \(b\) of eliminations the degree ratios to \(P\) are bounded
recursively by \(A\mapsto A(1+\lfloor A\rfloor)\). Thus large enough \(p\) leaves index at
least \(\delta P/2\).

\paragraph{Shortening all vectors.}
The variables left are now $b$ Witt vectors of length $m$. Raise the resulting polynomial to
\(\lceil2(b+1)/\delta\rceil\), obtaining \(R\) of index at least \((b+1)P\) and degree
\(O(P)\). On the shorter vectors \(U\), write \(R=\sum_I U^I R_I^p\), all entries of \(I\)
less than \(p\). Translate by \(\Delta\) modulo the individual \(\Delta_j^p\). Then each
\(R_I(U+\Delta)^p=R_I(U)^p\). The translated monomials \((U+\Delta)^I\) form a basis over
\(F[U]\), since the coordinate differences are triangular in \(\Delta\) with diagonal one,
preserve the truncation ideal in both directions by Frobenius, and a final ordinary shift of a
truncated monomial basis is triangular. Thus each \(R_I^p\) is a polynomial combination of the
translated coefficients of \(R\) of weights at most \(b(P-1)\), the maximal surviving weight.
It has index at least \(P\). A nonzero \(R_I\) has index at least \(P/p\) and weight
\(O(P/p)\), so induction applies.
\end{proof}

\section{Poles along the ramification divisor}\label{sec:poles}

In the notation of Section~\ref{sec:negative}, we bound denominators uniformly for a finite
projection. We will apply the zero estimate of Section~\ref{sec:index} on the projection
space. Before reduction choose a finite linear projection \(h:Y\to\mathbf P^n\) of degree
\(e\). The projection is given by $n+1$ sections of $H$, so $h^*\OO(1)=H$. It is flat by
smoothness and equal dimension, and generically \'etale. We choose the projection on the
geometric generic fiber and include its definition, degree and generic separability in the
finite data to be spread. Choose a nonzero homogeneous form \(G\) of degree \(a\) on \(\mathbf
P^n\) whose pullback divisor contains the Jacobian divisor \(R\) of \(h\) and the inverse
image of the hyperplane \(x_0=0\). Finiteness lets us take a sufficiently high power of a form
on the image of their union. Spread these choices and the divisor inequality with the earlier
data. We now work on a reduction and its lift.

Take the section $\sigma$ of Lemma~\ref{lem:negative}. Over \(G\ne0\), use the lifted
projection as \'etale coordinates. Translate the affine coordinates by \(n\) Witt variables
\(\Delta\), and expand \(\sigma\) after this translation in the unique formal lift at the
chosen sheet. Identify the translated twist with the original using the action at level zero
of the projective matrix \(x_i\mapsto x_i+\Delta_i x_0\), \(i>0\), fixing \(x_0\). In the
affine frame this is ordinary translation by Witt addition. Write $\sigma_\alpha$ for the
coefficient of $\Delta^\alpha$ in this formal expansion, regarded as a section in the original
coordinates. Its energy in the original jet is at most \(t\), by Witt addition, since base
coefficients and line transport use only level zero.

\begin{lem}\label{lem:denom}
Let $w(\alpha)$ be the weight of the increment monomial, and put $B_1=m+2$, $B_2=3m$.
\begin{enumerate}
\item The coefficient $\sigma_\alpha$ extends to a section of $J_t(-\lambda H+B_1 w(\alpha)R)$.
\item Express $x_0^\lambda\sigma$ generically as a polynomial in the positive slots $\xi$ of
the affine projection coordinates. Its coefficients have poles bounded by $B_2tR$.
\end{enumerate}
\end{lem}
\begin{proof}
Fix the discrete valuation ring \(A\) at a prime divisor of \(Y_p\), with fraction field
\(L\). Use lifted source \'etale coordinates near its center and a target projective chart
containing the center's image. Evaluate at an integral Witt point \(q\) with the prescribed
base, possible by formal \'etaleness. For the first bound use a universal such point by
extending \(A\) to the localization of its polynomial ring in source positive slots at the
prime generated by its uniformizer. This is a discrete valuation ring measuring the minimum
valuation of the polynomial coefficients.

Let \(d\in W(A)\) be the determinant of the local Jacobian at \(q\), \(u=d_0\ne0\) a local
equation for \(R\) up to a unit. The Taylor series for \(h\) in source \'etale displacements
at \(q\) has integral coefficients. Its inverse over \(W(L)\) has homogeneous degree \(\nu\)
denominator dividing \(d^{2\nu-1}\). Indeed the linear inverse has denominator \(d\). A
nonlinear term using \(l\ge2\) inverse parts of total degree \(\nu\) has denominator at most
\(d^{2\nu-l}\) before one final multiplication by the linear inverse. The same bound holds
after any integral substitution with zero constant term. Write \(I\) for the positive-level
ideal, with \(I^{m+1}=0\) by the pure slot product. Since $[u]-d\in I$, expanding
$[u]^{b+m}=(d+([u]-d))^{b+m}$ gives
\[
                          [u]^{b+m}\in d^b W(A)\qquad(b\ge1).
\]

\paragraph{Translation.}
The matrix translation in the chosen projective chart is an integral power series in Witt
displacements with zero constant term, since its chart denominator is a unit at the origin.
Scale each input by the Witt factor \([u]^{B_1}\). Every degree \(\nu\) inverse term now
evaluates integrally since \(\nu B_1\ge 2\nu-1+m\). Precisely, work modulo each power of the
ideal of scalar increment variables. The Witt vectors vanishing at zero form a nilpotent ideal
there by nilpotence at level zero and of \(I\), so the evaluations terminate. Integral inverse
terms give integral translated coordinates and hence a point by formal \'etaleness, compatible
under truncation by uniqueness over \(L\). The induced line transport is integral and
invertible. The scalar coefficient at \(\alpha\) has been multiplied by \(u^{B_1w(\alpha)}\)
by Teichm\"uller scaling. The valuation test above bounds every coefficient of
\(\sigma_\alpha\). Local freeness and normality extend across codimension two.

\paragraph{Change of coordinates.}
Represent \(h(q)\) by integral homogeneous Witt coordinates with one unit. Write \(w\) for the
zeroth slot of its first coordinate and \(a_i\) for the base affine ratios to that coordinate.
At the generic point \(w\ne0\). Replace the homogeneous tuple by
\[
                   ([w],\ [w](a_i,\xi_{1i},\ldots,\xi_{mi})_{i=1}^n),
\]
where the second notation lists \(n\) coordinates, each multiplied by \([w]\). These are
integral over \(A[\xi]\), because the bases are unchanged and positive entries are
\(w^{p^j}\xi_{ji}\). The same unit chart still works, so the displacement belongs to \(I\) and
is integral. The inverse series vanishes in degrees above \(m\). The single factor
\([u]^{3m}\) clears all its denominators. Therefore multiplying the moved source coordinates
by that factor gives integral Witt vectors, including the original integral summands. Each
source slot \(j>0\) has pole order at most \(3mp^j\operatorname{ord}(u)\). In an integral
local frame of the twist the polynomial has energy \(\le t\), hence positive-slot weight \(\le
t\). The base has not moved and \(x_0^\lambda\) is regular. This proves the second bound,
including at infinity.
\end{proof}

\section{Applying a derivative on the curve}\label{sec:deriv}

\begin{proof}[Proof of Proposition~\ref{prop:cuts}]
Fix $m,T$ as in Lemma~\ref{lem:negative}, so $t=MTp^m$. The geometric data, the two pole
constants of Section~\ref{sec:poles} and the ratio $t/p^m$ are fixed independently of the
large prime $p$.

\paragraph{A single polynomial on the projection space.}
Choose \(\epsilon>0\) with \(aB_1\epsilon<1/(2M)\). Over the affine projection take the norm
along \(h\), keeping the variables \(\xi\) fixed, of
\[
                      (h^*G)^{B_2t}x_0^\lambda\sigma.
\]
By Lemma~\ref{lem:denom}(2) its coefficients before norm are sections of \(h^*\mathcal
O(aB_2t)\). The determinant on the finite locally free algebra gives coefficients of the norm
in $\OO_{\PP^n}(eaB_2t)$. It is nonzero by the field norm at the generic point. Dehomogenizing
gives a polynomial on \(W^n\) of weighted degree at most \(e(aB_2+1)t\), counting both the
base and positive slots. Over a geometric point with \(G\ne0\), the \'etale cover splits over
the formal increment ring, by lifting its \(e\) distinct special points. Thus the translated
norm is the product of \(e\) translated series of \(\sigma\) in the affine frame times units.
If one sheet has no nonzero coefficient below weight \(\epsilon t\), the norm has index at
least $\epsilon t$. Here the factors coming from $G$ and $x_0$ have nonzero constant term, and
the norm is evaluated in the same projection coordinates on every sheet.

Apply Lemma~\ref{lem:index} with degree ratio \(e(aB_2+1)MT\) and index ratio \(\epsilon MT\),
independent of \(p\). Homogenize the resulting base polynomial, multiply by \(G\) and pull
back by the linear projection. We get a form of bounded degree \(D\), nonzero on \(Y_p\),
outside whose zero locus every jet admits a nonvanishing \(\sigma_\alpha\) with
\(w(\alpha)<\epsilon t\). Multiplying it by \((h^*G)^{B_1w(\alpha)}\) gives a global section
of \(J_t(-\lambda'H)\) by Lemma~\ref{lem:denom}(1), where
\[
               \lambda'=\lambda-aB_1w(\alpha)\ge t/(2M).
\]

\paragraph{Reduction of an individual curve.}
Take a characteristic-zero curve map in Proposition~\ref{prop:cuts} whose image is
contained in no proper cut of degree at most $D$.
Spread it together with the parameter of its target fiber in the good model over a finitely
generated domain over \(\mathbb Z\). Preserve smooth geometrically integral projective fibers,
the genus, the pullback degree, and the nonexistence of a proper cut of degree at most \(D\)
containing the image. The last condition spreads since for each of the finitely many degrees
the existence of such a form is constructible by projecting the incidence conditions on forms
(vanishing everywhere on a fiber is the complement of existence of a point of nonvanishing).
Shrink to a base smooth over an open of \(\operatorname{Spec}\mathbb Z\) by generic
smoothness. All of the preceding choices can be made over this common model. Its image
contains all sufficiently large primes. Choose such a geometric point over \(\overline{\mathbb
F}_p\) and lift to \(W_{m+1}(\overline{\mathbb F}_p)\) by smoothness, so the entire morphism
lifts.

On the reduced curve choose a point mapping outside the bounded cut and any Witt jet there.
Its image selects a cleared derivative whose pullback is nonzero. By \eqref{eq:symbols} some
filtration factor has a nonzero section on the curve after twisting. Indeed, take the first
subbundle of the filtration containing the section and project to its quotient. For a curve
this factor before twisting is \((\Omega_C^1)^q\) with \(0\le q=\sum_j p^j u_j\le t\).
Nonnegativity of the degree gives
\[
                0<\lambda'\deg f^*H \le q(2g(C)-2).
\]
Hence \eqref{eq:curve} holds with \(c=2M\) on this curve and, by the preserved numerical data,
in characteristic zero. This proves the bounded-degree alternative, uniformly after shrinking
the original family.
\end{proof}

\section{From moving cuts to a fixed open}\label{sec:fixed}

\begin{proof}[Proof of Theorem~\ref{thm:curve}]
The assertion is vacuous in dimension zero. In positive dimension we use the relative
dimension argument of \cite{Vojta}. We include the details because the form in
Proposition~\ref{prop:cuts} can change with the curve.

\paragraph{A minimal family.}
Suppose the asserted bound on an open fails. Call \(f:C\to Y\) bad at \(N\ge1\) if nonconstant
and \(2g(C)-2<\deg f^*H/N\). Consider smooth projective families \(T\to S\) with geometrically
integral fibers over smooth integral bases, with dominant evaluation \(e:T\to Y\) generically
finite onto its image on the generic fiber. Require that for every integer \(N_0\), lifts of
curves bad at some \(N\ge N_0\) to individual fibers of \(T\) have dense union in \(T\). The
trivial family $Y$ over a point qualifies. Indeed, if one tail were contained in a proper
closed subset, its complement would be an open with the asserted bound. Choose least relative
dimension \(s\ge1\). Restricting to any open of \(S\) preserves the property.

The geometric generic fiber \(F\) is of general type. Indeed the differentials pulled from
\(Y\) have rank \(\dim Y\) generically on \(T\) and span the relative cotangent by generic
finiteness on the fiber and separability. More precisely, the map $e^*\Omega_Y^1\to\Omega_T^1$
is generically injective and its composite to $\Omega^1_{T/S}$ is generically surjective.
Complete them to a basis by differentials from \(S\), regular after shrinking. Wedge with
these to map \(e^*K_Y\to K_T\) nontrivially, and restrict to \(F\) to land in \(K_F\) up to a
constant line. In a Kodaira decomposition of \(K_Y\), the ample part pulls back big on \(F\)
by generic finiteness onto the image and the effective part restricts effectively by dominance
of \(e\). This proves bigness.

\paragraph{The incidence family.}
Choose a relative embedding with hyperplane class \(A\) such that \(A-e^*H\) is nef on the
fibers by taking a high relatively very ample power and shrinking. Apply
Proposition~\ref{prop:cuts} to \(T/S\), giving \(D,c\). For \(N>c\), each bad lift must lie in
a proper degree \(\le D\) cut of its fiber since its $A$-degree is at least its degree on $Y$.
Indeed a lift $g$ with no such cut would give $N(2g(C)-2)<\deg_C f^*H\le\deg_C g^*A\le
c(2g(C)-2)$, which is impossible since $\deg_C f^*H>0$.

Parameterize those forms by the open of the finite union of relative spaces of forms where a
form does not vanish identically on its fiber. Let \(I\to P_0\) be the incidence space of
their zero loci over this parameter. It is projective with fibers of dimension at most
\(s-1\). For every bad lift with \(N>c\), choose one such form. The lifted curve now maps to
\(I\) with constant parameter. The closures in \(I\) of the unions of these maps for \(N\ge
N_0\) form a descending chain, hence stabilize. Some reduced irreducible component \(Z\) of
the stable closure dominates \(T\), by the required density on \(T\). For each sufficiently
large \(N_0\) the maps contained in \(Z\) have dense union there, by deleting the other
components and using irreducibility of each curve image.

\paragraph{Passing to a smaller relative dimension.}
Let \(P_1\subset P_0\) be the reduced image of \(Z\), closed by properness. Normalize \(P_1\)
in the relative algebraic closure of its function field in that of \(Z\), obtaining a finite
map \(P_2\to P_1\). The component of \(Z\times_{P_1}P_2\) given generically by that chosen
field inclusion is birational to \(Z\) and has geometrically integral generic fiber over
\(P_2\), by characteristic zero and relative algebraic closedness. Resolve that component
projectively, then shrink \(P_2\) to a smooth open to obtain a smooth projective family with
geometrically integral fibers. Its total space maps birationally to \(Z\), hence is an
isomorphism over some dense open there. Its relative dimension is at most \(s-1\), and its
evaluation to \(Y\) is dominant. On its generic fiber evaluation is generically finite onto
its image, since over this isomorphism open the map into the corresponding old fiber is
quasi-finite and the generic point maps to the generic point of \(T\), where \((e,T\to S)\) is
quasi-finite.

For each tail the curves meeting that isomorphism open still lift densely. Their rational
lifts have constant parameter in \(P_2\) since the parameter lies in a finite fiber over a
fixed closed point of \(P_1\). Properness of the new fiber extends each lift to a morphism on
its original smooth curve. Thus this is a qualifying family of smaller relative dimension, a
contradiction. This proves the required bound on a fixed dense open.
\end{proof}

With the curve estimate proved, the degree calculation \eqref{eq:slice} gives
Theorem~\ref{thm:height} and Corollary~\ref{cor:generic}. The construction of
Section~\ref{sec:descent} then gives Theorem~\ref{thm:main} over the original extension $K/k$.

\end{document}